\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tikz,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
 pdftitle={Embeddings and edge colourings of ordinal product graphs},
 pdfauthor={Obinna Okechukwu},
 pdfsubject={Infinite graphs and partition relations},
 pdfkeywords={Infinite graphs, well-orders, partition relations, Ramsey theory, Folkman's theorem}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\FU}{FU}
\newcommand{\T}{\mathcal T}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\C}{\mathcal C}
\newcommand{\Cuts}{\mathcal P}
\newcommand{\Sides}{\mathcal S}
\newcommand{\HH}{\mathcal H}
\newcommand{\W}{\mathcal W}
\newcommand{\N}{\mathbb N}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textup{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\textup{arXiv:#1}}}
\AtBeginDocument{\lefthyphenmin=2\relax\righthyphenmin=3\relax}
\title{Embeddings and edge colourings of\\ ordinal product graphs}
\author{Obinna Okechukwu}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Let $T_r(\alpha)$ be the incomparability graph of the product of $r$ copies of an ordinal $\alpha$. For infinite $\alpha$, we show that $T_r(\alpha)$ admits a homomorphism to some $T_s(\beta)$ exactly when $s\ge r$, answering a question of Erd\H{o}s and Hajnal. For graphs represented by well-orders with prescribed cuts, we reduce edge-colouring forcing to a finite test on the cuts. For $r\ge2$ and $q\ge1$, the least dimension of a host forcing a monochromatic copy of $T_r(\omega)$ in $q$ colours is $1+\FU(r-1,q)$, where $\FU$ is the finite unions number; for $r=3$ and $q=2$ it is six. The union of the classes $\T_r$ has the Galvin--Ramsey property for finite but not countably infinite palettes. Requiring repeated comparisons gives integral covering numbers, while fractional covering numbers give the exponential growth rate for products of cut sides.
\end{abstract}
\noindent\textbf{Keywords.} Infinite graphs, well-orders, partition relations, Ramsey theory, Folkman's theorem.

\smallskip
\noindent\textbf{2020 Mathematics Subject Classification.}
Primary 05C63. Secondary 03E02, 05C55, 05D10.

\section{Introduction}\label{intro}
For an ordinal $\alpha$ and a positive integer $r$, let $T_r(\alpha)$ have as vertices all $r$-tuples of elements of $\alpha$. Join $x$ and $y$ when
\begin{equation}\label{incomp}
                 x_i<y_i\quad\text{and}\quad x_j>y_j
                 \qquad\text{for some } i,j\in[r],
\end{equation}
where $[r]=\{1,\ldots,r\}$. Write $\T_r$ for the class of graphs embeddable in $T_r(\alpha)$ for some $\alpha$. All graphs are simple. A homomorphism preserves edges and an embedding is an injective homomorphism. A copy need not be induced.

Erd\H{o}s and Hajnal~\cite[p.~121]{EH70} asked whether every graph in some $\T_r$ belongs to $\T_2$.

\paragraph{The convention in the original question.}
The defining line on p.~121 of~\cite{EH70} prints $t_i<t_i'$ and $t_j'>t_j$. The ordered pair of indices used later on that page has the opposite comparisons in~\eqref{incomp}, as does the two-coordinate construction in~\cite[p.~371, (1)]{EH67}. This reading also gives the stated absence of an infinite clique. Indeed, in a sequence of distinct pairwise adjacent vertices, colour each pair of positions by a coordinate decreasing from the earlier to the later vertex. Ramsey's theorem gives an infinite descent in one coordinate. With two comparisons in the same direction the diagonal would be an infinite clique for $r\ge2$. We use~\eqref{incomp} throughout, including in the discussion of the Galvin--Ramsey property in Section~\ref{ramsey}.

\begin{theorem}\label{dim}
Let $\alpha$ be infinite and let $r,s$ be positive integers. There is a homomorphism from $T_r(\alpha)$ to $T_s(\beta)$ for some ordinal $\beta$ if and only if $s\ge r$. In that case one may take $\beta=\alpha$ and the map injective.
\end{theorem}

Taking $r=3$, $s=2$ and $\alpha=\omega$ gives a counterexample. Every finite graph on $n$ vertices embeds in $T_2(n)$, since the pairs $(i,n-1-i)$ for $0\le i<n$ form a clique. For the infinite obstruction, orient some edges so that exactly one coordinate decreases. Each such edge must decrease in at least one output coordinate. Ramsey's theorem gives an infinite set on which the choice of such an output depends only on the decreasing input coordinate. If two inputs share an output, alternate their drops. Each of the two indices can fall by one on its own step and rise by three on the other. The output coordinate would descend forever. Section~\ref{walks} makes this argument precise.

A graph $H$ \emph{forces} $G$ in $q$ colours if every $q$-colouring of its edges contains a monochromatic copy of $G$. For positive integers $k,q$, write $\FU(k,q)$ for the finite unions (Folkman) number: the least $n$ such that every $q$-colouring of the nonempty subsets of $[n]$ admits $k$ pairwise disjoint nonempty sets with all their nonempty unions the same colour. There is no restriction on how the sets interlace.

\begin{theorem}\label{fu}
Let $r\ge2$ and $q\ge1$ be integers. The least $s$ for which some host in $\T_s$ forces $T_r(\omega)$ in $q$ colours is
\begin{equation}\label{threshold}
                              1+\FU(r-1,q).
\end{equation}
This is also the least $s$ such that each $G\in\T_r$ is forced in $q$ colours by some host in $\T_s$.
\end{theorem}

The results below separate three questions about these representations.
\begin{itemize}
\item Theorem~\ref{dim} determines which product dimensions admit a homomorphism.
\item Theorem~\ref{criterion} reduces forcing for prescribed cut families to a finite test. Theorem~\ref{fu} and Corollary~\ref{gr} give the dimension threshold and the finite-versus-countable palette distinction for all cuts.
\item Theorems~\ref{multi} and~\ref{rate} identify repeated comparisons with integral covering and determine the exponential rate for Cartesian products of cut sides.
\end{itemize}

To see the source of the finite unions, order the vertices by each coordinate, breaking ties by a well-order. An edge divides the coordinates into two nonempty parts according to which endpoint comes first. We call this unordered partition a \emph{cut} of the coordinate set. Consider any copy of $T_r(\omega)$ in a host in $\T_s$. Restrict to increasing tuples and to pairs whose entries, when sorted, come in successive pairs, one entry from each tuple. On a common infinite subset of the ground set, each host order follows a single input coordinate on all such pairs. Every cut occurs there. A cut with one side $\{i\}$ forces at least one host order to follow $i$. Thus the $s$ host coordinates fall into $r$ nonempty groups. Conversely we can repeat the $r$ orders according to any such grouping.

A cut of $[s]$ is specified by its side avoiding $s$. The cuts obtained from the input are then exactly the nonempty unions of the $r-1$ groups missing $s$. These groups lie in $[s-1]$, and any unused elements can join the group containing $s$. This accounts for both shifts by one in~\eqref{threshold}. Conversely, given a subset colouring with no such monochromatic unions, give each host edge the colour assigned to the side of its cut avoiding $s$. Every copy of $T_r(\omega)$ then uses at least two colours.

For the upper bound we must allow different colours on edges of the same cut. We construct a host large enough to make the colours depend only on cuts before choosing the groups.

Theorem~\ref{criterion} gives this reduction for arbitrary prescribed families of cuts and any nonempty set of colours. It also determines how many colours must remain on a copy. For $r=3$ and $q=2$ the least host dimension is six. Within dimension three itself one can give the three cuts different colours, making all three unavoidable on a copy of $T_3(\omega)$. In Sections~\ref{covers} and~\ref{products} the number of times a coordinate is used gives integral and fractional transversal numbers.

\section{An alternating walk}\label{walks}
Identify $\omega$ with $\N=\{0,1,\ldots\}$. For a linearly ordered set $X$ identify $[X]^r$, the set of its $r$-element subsets, with the strictly increasing $r$-tuples. Call $x,y\in[X]^r$ \emph{separated} if $x_i\ne y_i$ for every $i$ and
\[
             \max(x_i,y_i)<\min(x_{i+1},y_{i+1})\qquad(1\le i<r).
\]
Thus each successive pair in the sorted union contains one entry of each tuple. Put $S(x,y)=\{i:x_i<y_i\}$. Given the union, the set $S(x,y)$ determines the ordered pair $(x,y)$.

We use the infinite Ramsey theorem~\cite[Theorem~A]{Ramsey} in the following form. For a finite colouring of the $k$-sets of an infinite subset of $\N$, some infinite subset has all its $k$-sets the same colour. For $k=1$ this is the pigeonhole principle. To pass from $k$ to $k+1$, select the least available point and thin the remaining infinite tail by induction so that all its $k$-sets have the same colour upon adjoining the selected point. Iterate in the thinned tail. Infinitely many selected points have the same assigned colour, and the first point of any $k+1$ of these determines their colour.

For $r\ge2$ put an arc $x\to y$ of type $i$ on $[\N]^r$ whenever $x,y$ are separated and $S(x,y)=[r]\setminus\{i\}$. When $r=2$ the two orientations of an edge have different types. We allow a directed walk to revisit vertices.

\begin{proposition}\label{arcs}
The least number of colours in a colouring of these arcs with no infinite monochromatic directed walk is $r$.
\end{proposition}

\begin{proof}
Colour by type. An infinite walk of type $i$ would decrease the natural number in position $i$ at every step.

Conversely, given a finite colouring, record on each $2r$-set the colours of the $r$ arcs with this union, in order of type. On an infinite homogeneous set $M=\{m_0<m_1<\cdots\}$ each type $i$ has one colour $c_i$. Suppose $c_i=c_j$ with $i\ne j$. We need two steps whose net effect allows the same two steps to be repeated. A drop of one place followed by a rise of three, or these moves in the other order, gives the same gain of two.

At time $2n$ use $m_{a_k}$ in position $k$, where $a_k=10k+2n$. At time $2n+1$ change the indices by $-1$ at $i$, by $3$ at $j$, and by $1$ elsewhere. At time $2n+2$ use $m_{a_k+2}$ in every position $k$, as in Figure~\ref{walkfig}. The index intervals $[a_k-1,a_k+3]$ are disjoint and increasing with $k$. Hence the tuples are increasing and consecutive tuples are separated. The drops occur first at $i$ and then at $j$. Repeating gives an infinite walk of their common colour. Thus all $c_i$ are distinct.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.05cm,y=.48cm,font=\small,>=stealth]
\foreach \off/\tagname/\midval in {0/$i$/-1,4/$j$/3,8/{$k\notin\{i,j\}$}/1}{
 \begin{scope}[shift={(\off,0)}]
 \node at (1,4.75) {Position \tagname};
 \foreach \t in {0,1,2} \draw[black!25] (\t,-1.35)--(\t,3.4);
 \draw[dashed,black!40] (-.25,0)--(2.25,0);
 \ifnum\midval<0
   \draw[->,very thick,shorten >=2pt] (0,0)--(1,\midval);
   \node[below] at (1,\midval) {$-1$};
 \else
   \draw[->,shorten >=2pt] (0,0)--(1,\midval);
   \node[above] at (1,\midval) {$\midval$};
 \fi
 \ifnum\midval>2
   \draw[->,very thick,shorten >=2pt] (1,\midval)--(2,2);
 \else
   \draw[->,shorten >=2pt] (1,\midval)--(2,2);
 \fi
 \foreach \a/\b in {0/0,1/\midval,2/2} \fill (\a,\b) circle (1.5pt);
 \node[left] at (0,0) {$0$};
 \node[right] at (2,2) {$2$};
 \end{scope}
}
\end{tikzpicture}
\caption{Offsets from each position's initial index at three successive times. The heavy arrows mark the only drop in each step. Every position ends two places ahead, so the same moves can start again.}\label{walkfig}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{dim}]
Appending $s-r$ zero coordinates works when $s\ge r$. For the converse we may assume $r\ge2$. Since $\alpha$ contains $\omega$, the endpoints of every arc above are adjacent in $T_r(\alpha)$. Under a homomorphism to $T_s(\beta)$, colour each arc by the least coordinate decreasing between its images. Such a coordinate exists by~\eqref{incomp}. A monochromatic infinite walk would give an infinite strictly decreasing sequence in the ordinal $\beta$, so Proposition~\ref{arcs} gives $s\ge r$.
\end{proof}

In particular $\T_2\subsetneq\T_3\subsetneq\cdots$. Retaining just the undirected edges underlying the arcs on $[\N]^r$ already gives a graph of least dimension $r$.

\section{A criterion in terms of cuts}\label{criterionsection}
An edge can have several coordinates decreasing in either orientation. To keep track of all of them, we determine how a well-order compares separated pairs. In this section $r,s\ge2$. We work in set theory with choice.

\subsection{Comparisons on separated pairs}
Leeb's theorem gives signed lexicographic comparisons on finite subsets~\cite[Theorem~1.2 and Lemma~3.8]{Leeb}; for separated pairs we give a direct argument that selects one coordinate and uses well-foundedness to fix its direction.

\begin{lemma}\label{coordinate}
For any well-orders $\prec_1,\ldots,\prec_s$ on $[\N]^r$ there are an infinite $M\subseteq\N$ and a map $\phi:[s]\to[r]$ such that for every separated $x,y\in[M]^r$,
\[
                  x\prec_j y\quad\Longleftrightarrow\quad
                  x_{\phi(j)}<y_{\phi(j)}\qquad(j\in[s]).
\]
\end{lemma}

\begin{proof}
Colour each $2r$-set by the table of truth values of $x\prec_j y$ for all $j$ and all $2^r$ patterns $S(x,y)$ on that union. The table has finitely many possibilities. Ramsey's theorem gives an infinite homogeneous set $M$. Fix $j$ and put $A\in\W$ if the pattern $S(x,y)=A$ gives $x\prec_j y$ there. Swapping the tuples shows that exactly one of $A$ and $A^c=[r]\setminus A$ belongs to $\W$.

First, $[r]\in\W$. Write $M=\{m_0<m_1<\cdots\}$ and let $u(n)_i=m_{n+3i}$. Consecutive tuples are separated and increase in every position. If $[r]\notin\W$, the sequence $u(0),u(1),\ldots$ would descend in $\prec_j$. Since exactly one of a set and its complement belongs to $\W$, it follows that $\varnothing\notin\W$.

Next we force an intersection by transitivity. Given $A,B\in\W$, choose $3r$ entries of $M$ and split them into consecutive triples. In triple $i$ assign the entries to $x_i,y_i,z_i$ in the order of Table~\ref{triple}. The three pairs are separated. The patterns for $(x,y)$ and $(y,z)$ are $A$ and $B$, so $x\prec_j y\prec_j z$. The pattern for $(x,z)$ is $A\cap B$, which therefore belongs to $\W$.
\begin{table}[ht]
\centering
\caption{Local rankings giving the intersection. When just one of $A,B$ contains $i$, the comparison of $x_i$ and $z_i$ is free. Putting $z_i$ first of these two excludes $i$ from $S(x,z)$.}\label{triple}
\smallskip
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{.72\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Position of $i$ & Least & Middle & Greatest\\
\midrule
$A\cap B$ & $x_i$ & $y_i$ & $z_i$\\
$A\setminus B$ & $z_i$ & $x_i$ & $y_i$\\
$B\setminus A$ & $y_i$ & $z_i$ & $x_i$\\
$(A\cup B)^c$ & $z_i$ & $y_i$ & $x_i$\\
\bottomrule
\end{tabular*}
\end{table}

Since $\W$ is finite, its intersection belongs to $\W$ and is nonempty. Choose $i$ in the intersection. Every set containing $i$ belongs to $\W$ because its complement cannot belong. In particular $\{i\}\in\W$, so $i$ is unique. Set $\phi(j)=i$ for each $j$.
\end{proof}

This is the decisive-coalition argument associated with Arrow's theorem~\cite[p.~342]{Arrow}. Compare the intersection argument in~\cite{HP}. Here the dependence on the coordinate comparisons comes from Ramsey's theorem. Well-foundedness is used only to put $[r]$ in $\W$.

\subsection{Allowed cuts}
Let $\Cuts_r$ be the set of unordered pairs $\{A,A^c\}$ with $\varnothing\ne A\subsetneq[r]$. Given $\varnothing\ne\A\subseteq\Cuts_r$, let $\C(\A)$ consist of the graphs whose vertices admit $r$ well-orders $\prec_1,\ldots,\prec_r$ such that
\[
       \big\{\{i:x\prec_i y\},\{i:y\prec_i x\}\big\}\in\A
                         \qquad(xy\in E(G)).
\]
Orders may be repeated and there is no condition on nonedges.

In particular $\C(\Cuts_r)=\T_r$. Indeed, given an embedding into an ordinal product, order vertices by each coordinate, breaking ties by a fixed well-order of the vertices. These are well-orders, since a least coordinate value can be chosen first and then a least vertex attaining it. Both strict comparisons on each edge survive. Conversely, map each vertex to its positions in the orders, taking an ordinal at least as large as their order types. Each position alone distinguishes vertices, and the cut condition gives~\eqref{incomp}.

For an ordinal $\theta$ write $U_{\A}(\theta)$ for the graph on $[\theta]^r$ whose edges are the separated pairs with $\{S(x,y),S(y,x)\}\in\A$. The coordinate orders with ties broken show that $U_{\A}(\theta)\in\C(\A)$. Every $2r$-set supports exactly one such unordered pair for each cut in $\A$. On finite ground sets these are unions of type-graphs in the sense of Avart, Kay, Reiher and R\"odl~\cite[Definition~1.3]{AKRR}. Their Theorem~1.8 estimates the chromatic number of a finite graph for a specified type. We use a family of types on an infinite ground set to test edge colourings.

Fix also $\varnothing\ne\B\subseteq\Cuts_s$. For $\phi:[s]\to[r]$ define
\[
          \phi^*\{A,A^c\}=\{\phi^{-1}(A),\phi^{-1}(A^c)\}.
\]
Call $\phi$ \emph{admissible} if $\phi^*K\in\B$ for every $K\in\A$. In particular each inverse image must be nonempty. Choosing the $\phi(j)$th order for position $j$ transforms every cut $K$ into $\phi^*K$.

\begin{theorem}\label{criterion}
Let $Q$ be a nonempty set and $d$ a positive integer. The following statements are equivalent.
\begin{enumerate}
\item[\textup{(i)}] For every $G\in\C(\A)$ there is $H\in\C(\B)$ such that every colouring $E(H)\to Q$ admits a copy of $G$ using at most $d$ colours on its edges.
\item[\textup{(ii)}] Statement \textup{(i)} holds for the single graph $G=U_{\A}(\omega)$.
\item[\textup{(iii)}] For every $c:\B\to Q$ there is an admissible $\phi:[s]\to[r]$ with
\[
                       |\{c(\phi^*K):K\in\A\}|\le d .
\]
\end{enumerate}
\end{theorem}

Even for infinite $Q$ the last test is finite. Only the partition of $\B$ into colour classes matters, and it can have at most $\min(|Q|,|\B|)$ parts.

\begin{proof}[Proof of \textup{(i)} $\Rightarrow$ \textup{(ii)} $\Rightarrow$ \textup{(iii)}]
The first implication follows from the coordinate representation of $U_{\A}(\omega)$. For the second, fix orders representing the promised host $H$. Given $c$, colour each edge of $H$ by $c$ of its cut in these orders. Take a copy as in \textup{(ii)} and pull the orders back along its embedding. Apply Lemma~\ref{coordinate} to the resulting $s$ well-orders on $[\N]^r$.

Every $K\in\A$ occurs on an edge from the homogeneous set. The comparisons there show that its image has cut $\phi^*K$, so this cut belongs to $\B$ and its colour occurs on the copy. The same $\phi$ works for all $K$, giving \textup{(iii)}.
\end{proof}

\subsection{A host for arbitrary sets of colours}
For the reverse implication we must make a whole table constant, one entry per host cut. We also need enough room to realise well-orders of arbitrary order type. We use the equal-target case of Erd\H{o}s--Rado to homogenise the complete cut-colour table at once.

\begin{lemma}\label{er}
Given a positive integer $k$, a nonempty set $L$ and an infinite ordinal $\gamma$, there is an ordinal $\theta$ such that every colouring of $[\theta]^k$ by $L$ is constant on $[Z]^k$ for some $Z$ of order type $\gamma$.
\end{lemma}

\begin{proof}
Set $\kappa=\max(\aleph_0,|L|,|\gamma|)$ and define $\beth_0(\kappa)=\kappa$, $\beth_{i+1}(\kappa)=2^{\beth_i(\kappa)}$. The Erd\H{o}s--Rado partition relation with equal targets~\cite[Theorem~39 and its corollary, pp.~467--470]{ER} gives a homogeneous set of cardinality $\kappa^+$ for $\theta=\beth_{k-1}(\kappa)^+$ and at most $\kappa$ colours. Its order type is at least $\kappa^+>\gamma$, so take its initial segment of type $\gamma$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{criterion}, \textup{(iii)} $\Rightarrow$ \textup{(i)}]
Choose well-orders representing $G$. Let $\lambda$ be an infinite ordinal at least as large as each of their order types. Use Lemma~\ref{er} with
\[
                  k=2s,\qquad L=Q^{\B},\qquad \gamma=\lambda\cdot s
\]
and take $H=U_{\B}(\theta)$. This host is fixed before its edges are coloured.

Given a colouring, assign to each $2s$-set the function on $\B$ recording the colour of the unique separated edge for each cut with that union. On a set of type $\lambda\cdot s$ all tables are the same function $c$. Choose $\phi$ for this $c$ by \textup{(iii)}.

Split the homogeneous set into $s$ successive blocks of type $\lambda$. In block $j$ place the vertices of $G$ in the order $\prec_{\phi(j)}$ using an initial segment. Send each vertex to its tuple of positions in these blocks. Each block distinguishes all vertices, and successive blocks make every pair of image tuples separated. An edge of cut $K$ maps to an edge of cut $\phi^*K$, of colour $c(\phi^*K)$. This gives the required copy.
\end{proof}

\begin{corollary}\label{inclusion}
The inclusion $\C(\A)\subseteq\C(\B)$ holds exactly when an admissible map $[s]\to[r]$ exists.
\end{corollary}
\begin{proof}
With one colour and $d=1$, condition \textup{(i)} says that each $G$ embeds in a member of $\C(\B)$. Restricting the orders to the copy gives membership in $\C(\B)$. Conversely, under inclusion one may take $H=G$.
\end{proof}

For $\A=\Cuts_r$ and $\B=\Cuts_s$, admissibility means precisely surjectivity. The cut with side $\{i\}$ forces $i$ into the image, and a surjection preserves both nonempty sides. This gives another proof of the obstruction in Theorem~\ref{dim}, even for homomorphisms. Indeed, if $U_{\Cuts_r}(\omega)$ maps to $T_s(\beta)$, order its vertices by each image coordinate, breaking ties on the domain. Since every edge has both strict comparisons in the image, this gives membership in $\T_s$. Theorem~\ref{criterion}\textup{(ii)} with one colour now forces $s\ge r$.

\section{Finite unions and the number of colours}\label{ramsey}
For all cuts, the finite test asks for a partition of $[s]$ into $r$ blocks whose coarsenings into two blocks have the same colour. The classical input is Folkman's finite unions theorem~\cite[Corollary~3, p.~283]{GR}; see also Sanders~\cite{Sanders} for the finite-sums formulation. It gives $\FU(k,q)<\infty$ for every $k,q\ge1$. Its disjoint sets are not required to cover the ground set. In the reduction below, the unused points belong to the fibre containing the distinguished host coordinate.

\begin{proof}[Proof of Theorem~\ref{fu}]
Identify each cut of $[s]$ with the nonempty side avoiding $s$. For a surjection $\phi:[s]\to[r]$ the cuts $\phi^*K$ as $K$ ranges over $\Cuts_r$ correspond exactly to the nonempty unions of the $r-1$ fibres avoiding $s$, as illustrated in Figure~\ref{fibres}. Conversely any $r-1$ pairwise disjoint nonempty subsets of $[s-1]$ can be used as these fibres, taking the rest of $[s]$ for the last fibre. Thus condition \textup{(iii)} of Theorem~\ref{criterion} with $d=1$ holds exactly when $s-1\ge\FU(r-1,q)$.

This gives sufficiency for the whole class. For necessity, $T_r(\omega)$ contains $U_{\Cuts_r}(\omega)$ as a subgraph. Forcing the former forces the latter, so \textup{(ii)} gives \textup{(iii)}. A one-coordinate host has no edges and cannot work.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.79cm,y=.64cm,font=\small]
\foreach \x in {1,...,6}{
 \node at (\x,3.85) {$\x$};
 \foreach \y in {1,2,3} \draw[black!55] (\x-.48,\y-.37) rectangle (\x+.48,\y+.37);
}
\foreach \x/\y in {1/3,4/3,2/2,5/2,1/1,2/1,4/1,5/1}
  \fill (\x,\y) circle (3.4pt);
\foreach \x/\a in {1/A,2/B,3/C,4/A,5/B,6/C}
  \node at (\x,.18) {$\a$};
\foreach \y/\lab in {3/A,2/B,1/{A\cup B}} \node[anchor=east] at (0,\y) {$\lab$};
\node[anchor=east] at (0,.18) {Fibre};
\draw[thick] (5.46,.65) rectangle (6.54,3.39);
\node[align=left,anchor=west] at (7,2) {The side avoiding $6$\\omits all of $C$.};
\end{tikzpicture}
\caption{Three fibres in six coordinates. The dots give all three pulled-back cuts, represented by their sides avoiding $6$. The two free fibres may interlace. Coordinate $3$ joins $6$ in the unused fibre.}\label{fibres}
\end{figure}

\subsection{The first two-colour example}
\begin{corollary}\label{six}
The least $s$ for which some host in $\T_s$ forces $T_3(\omega)$ in two colours is six.
\end{corollary}
\begin{proof}
We need $\FU(2,2)=5$. On $[4]$ colour sets of sizes $1,4$ red and those of sizes $2,3$ blue. Two disjoint red sets must both be singletons, with blue union. Two disjoint blue sets must both be pairs, with red union.

On $[5]$ we can insist that the two sets be consecutive intervals. Colour the pairs $0\le i<j\le5$ by the colour of $\{i+1,\ldots,j\}$. From a fixed vertex three edges have a common colour. If none of the pairs of their other endpoints has that colour, those three endpoints form a triangle of the other colour. Thus there is a monochromatic triangle $i<j<k$, giving the two intervals and their union. Apply Theorem~\ref{fu}.
\end{proof}

\subsection{How many colours can be forced to remain?}
For $s\ge r$ and $|Q|\ge 2^{s-1}-1$, the least $d$ in Theorem~\ref{criterion} for the full cut families is $2^{r-1}-1$. Indeed, any surjection pulls distinct cuts back to distinct cuts, and there are $2^{r-1}-1$ cuts of $[r]$. An injective colouring of the host cuts attains the lower bound, again for $T_r(\omega)$ alone.

For a fixed family $\A$ one can evaluate the answer for every palette. The maps $K\mapsto\phi^*K$ on $\A$ coming from admissible $\phi:[r]\to[r]$ include the identity and are closed under composition. Write
\[
             p(\A)=\min_\phi|\{\phi^*K:K\in\A\}|
\]
over these maps. Forcing a copy can reduce the number of cuts to $p(\A)$. The reverse inequality comes from the fact that no further composition can reduce a minimum image.

\begin{proposition}\label{fixed}
For $\B=\A$ the least $d$ in Theorem~\ref{criterion} is $\min(|Q|,p(\A))$.
In particular two colours suffice to prevent monochromatic forcing in $\C(\A)$ unless two coordinates are separated by every cut of $\A$. If such coordinates exist then $\C(\A)=\T_2$.
\end{proposition}

\begin{proof}
Choose a map $e:\A\to\A$ of minimum image size among the indicated pullbacks. Using $e$ for any colouring gives the upper bound. Colour $e(\A)$ by a function $h$ using exactly $\min(|Q|,p(\A))$ colours, and colour $K$ by $h(e(K))$. For every admissible pullback $f$, the image $e(f(\A))$ is contained in $e(\A)$ and has at least $p(\A)$ elements by minimality. It equals $e(\A)$, so all the chosen colours occur on $f(\A)$.

If $p(\A)=1$, write $e=\phi^*$ and choose one index on each side of its unique image cut. Their two $\phi$-values are separated by every original cut. Conversely, if two coordinates are always separated, retaining their orders gives membership in $\T_2$. Any graph in $\T_2$ belongs to $\C(\A)$ by repeating its two orders on the two sides of any fixed cut in $\A$. Assigning the two always separated coordinates to the two sides of that fixed cut gives a constant pullback.
\end{proof}

For example, on $[4]$ allow the three cuts isolating $1,2,3$ respectively and the cut $\{\{1,4\},\{2,3\}\}$. Every admissible self-map hits $1,2,3$ because of their singleton cuts. The inverse images of these singleton sides are disjoint and nonempty, and no two are complementary since the third is nonempty. Hence at least three cuts remain. Fixing $1,2,3$ and sending $4$ to $1$ merges the first and fourth cuts and fixes the others. Thus $p(\A)=3$ although $|\A|=4$.

\subsection{The Galvin--Ramsey property}
Erd\H{o}s and Hajnal~\cite[p.~118]{EH70} call a class \emph{Galvin--Ramsey} if each of its members is forced in two colours by some member of the class. In the unrestricted version the same holds for every cardinal number of colours, with the host allowed to depend on the palette. These definitions concern subgraphs. For comparison, Henson~\cite[Theorem~2]{Henson} proves the induced version for finite comparability graphs.

\begin{corollary}\label{gr}
The class $\T_2$ has the unrestricted Galvin--Ramsey property. For every fixed $r\ge3$, the class $\T_r$ fails the two-colour property. The union $\bigcup_{r\ge2}\T_r$ has the property for every finite palette and fails it for a countably infinite palette.
\end{corollary}

\begin{proof}
There is only one cut on two coordinates, so Proposition~\ref{fixed} gives the first assertion. For $r\ge3$ there is also a direct two-colouring. In a representation of the host by $r$ well-orders, colour an edge red if the first $r-1$ orders disagree. The red graph lies in $\T_{r-1}$. On each blue edge the last order opposes the first, so the blue graph lies in $\T_2$. Neither contains $T_r(\omega)$ by Theorem~\ref{dim}.

For the union use Theorem~\ref{fu} for each finite palette. With countably many colours, give each cut in a finite representation of the host its own colour. Each colour graph lies in $\T_2$ by keeping one order from either side. No colour contains $T_3(\omega)$.
\end{proof}

Thus under~\eqref{incomp} the fixed-$r$ assertion of the unrestricted property on p.~121 of~\cite{EH70} holds for $r=2$ and fails for $r\ge3$. The union distinguishes the two properties discussed on p.~122 there. The obstruction uses the finite number of coordinates in each host, with no common bound on that number across the class.

\section{Repeated comparisons and transversals}\label{covers}
For a graph $G$ with an edge and an integer $b\ge1$, let $D_b(G)$ be the least number of well-orders in which each edge is compared at least $b$ times each way. Put $D_b(G)=\infty$ if no finite list works. Equivalently, disagreement on each edge must survive the deletion of any set of at most $b-1$ orders. The case $b=1$ gives the least dimension of a representation.

Let $\Sides$ consist of both sides of all cuts in $\A$. For a nonempty family $\HH$ of nonempty subsets of a finite set $V$, put
\[
 \tau_b(\HH)=\min\left\{\sum_{i\in V}m_i:
       m_i\in\mathbb Z_{\ge0},\quad
       \sum_{i\in S}m_i\ge b\quad(S\in\HH)\right\}.
\]
For $b=1$ a minimum uses only zeros and ones, so this is the smallest size of a transversal, a set meeting every member of $\HH$. Let $\tau^*(\HH)$ be the minimum for real nonnegative weights with right side one. Capping the weights at one shows that the minimum is attained.

\begin{theorem}\label{multi}
For each $b\ge1$,
\[
          D_b(U_{\A}(\omega))=\tau_b(\Sides)
                 =\max\{D_b(G):G\in\C(\A),\ E(G)\ne\varnothing\}.
\]
In particular $D_b(T_r(\alpha))=br$ for every infinite ordinal $\alpha$.
\end{theorem}
\begin{proof}
Interpret $m_i$ as the number of copies of the $i$th order. Repeating the representing orders of $G$ according to a minimum cover gives at least $b$ comparisons on each side of every edge.

For the lower bound start with any list witnessing the required multiplicity on $U_{\A}(\omega)$. Apply Lemma~\ref{coordinate} and put $m_i=|\phi^{-1}(i)|$. Each cut in $\A$ occurs on the homogeneous set, so the counts on its two sides satisfy exactly the two covering inequalities. The total weight equals the length of the list. For all cuts, singleton sides force $m_i\ge b$ for each $i$, and these weights suffice. The full product contains the countable test graph and belongs to $\T_r$.
\end{proof}

The symmetry between the two sides of each cut costs only one extra coordinate in representing an arbitrary family $\HH$. To see this, take $V=[n]$, adjoin a point $*$ and form the cuts
\[
       \big\{\{*\},[n]\big\},\qquad
       \big\{E,([n]\setminus E)\cup\{*\}\big\}\quad(E\in\HH).
\]
Let $G_{\HH}$ be the corresponding countable test graph, identifying $*$ with $n+1$. Its covering constraints reduce to $m_*\ge b$ and the constraints of $\HH$. Indeed every side containing $*$ is covered, and covering one $E$ covers $[n]$. Thus
\begin{equation}\label{anycover}
           D_b(G_{\HH})=b+\tau_b(\HH),\qquad
           1+\tau^*(\HH)\le \frac{D_b(G_{\HH})}{b}
                           \le1+\tau^*(\HH)+\frac nb .
\end{equation}
Dividing integral weights by $b$ gives the lower bound. Multiplying fractional weights by $b$ and rounding each up gives the upper bound.

For example, take all $k$-subsets of $[2k-1]$. A transversal can omit at most $k-1$ points, so $\tau_1=k$. Summing the constraints counts each weight $\binom{2k-2}{k-1}$ times, giving $\tau^*\ge(2k-1)/k$, attained by equal weights $1/k$. The dimension $D_1(G_{\HH})=k+1$ is unbounded in this family, though the limiting cost per comparison is $3-1/k$.

\section{Products of cut sides}\label{products}
There is a second way to recover the fractional transversal number. Index the coordinates by $[r]^n$ in lexicographic order and form one cut for each rectangle
\[
                 R=S_1\times\cdots\times S_n,\qquad S_i\in\Sides,
\]
with sides $R$ and $[r]^n\setminus R$. Write $\A_n$ for this family and $G_n=U_{\A_n}(\omega)$. Here $[r]^n$ denotes the Cartesian power of $[r]$, with repetitions allowed. In particular $\A_1=\A$. If $P_{S,i}=\mathbf1_{\{i\in S\}}$, the rectangles are the row supports of $P^{\otimes n}$, since the entry in column $(i_1,\ldots,i_n)$ is $\prod_{j=1}^n P_{S_j,i_j}$. The product here acts on the incidence matrix of the sides.

This construction preserves inclusions of represented classes. Given an admissible $\phi:[s]\to[r]$, the inverse image of a rectangle under its coordinatewise power is the product of the inverse images of its sides. Each factor is a side in the host family. The inverse image of the complement is the complement of this new rectangle. Corollary~\ref{inclusion} therefore gives $\C(\A_n)\subseteq\C(\B_n)$ whenever $\C(\A)\subseteq\C(\B)$.

The covering limit used below is classical. In the finite covering game of McEliece and Posner~\cite{MP}, take the hidden point to be $S\in\Sides$ and the search sets to be $\{S:i\in S\}$ for $i\in[r]$. A distribution on coordinates guarantees success probability at least $v>0$ exactly when division of its weights by $v$ gives a fractional transversal. Thus the optimal probability is $1/\tau^*(\Sides)$. Equivalently, the hypergraph with these search sets as edges is the dual incidence system to which~\cite[Theorem~1.6.2]{SU} applies. Pemantle, Propp and Ullman~\cite{PPU} treat tensor powers of more general integer programs. For the classical integral-to-fractional covering bound, see Lov\'asz~\cite{Lovasz}. We include the counting and sampling bounds to show how the graph dimensions enter.

\begin{theorem}\label{rate}
Put $\rho=\tau^*(\Sides)$. For every $n\ge1$,
\[
       \rho^n\le D_1(G_n)\le
             \left\lceil\rho^n(1+n\log|\Sides|)\right\rceil ,
\]
where the logarithm is natural. In particular,
\[
           \lim_{n\to\infty}D_1(G_n)^{1/n}
                   =\rho=\lim_{b\to\infty}\frac{D_b(G_1)}b .
\]
\end{theorem}

\begin{proof}
A set meeting every rectangle also meets the complement of every rectangle. Indeed, $\prod_j S_j^c$ is itself a rectangle and is disjoint from $\prod_j S_j$. Hence Theorem~\ref{multi} identifies $D_1(G_n)$ with the least number $t_n$ of points meeting all rectangles. Put $t_0=1$ for the single empty tuple.

Consider a minimum transversal and let $m_i$ count its points beginning with $i$. For any $S\in\Sides$, points beginning in $S$ must meet $S\times R'$ for every rectangle $R'$ in the remaining positions. Their projections therefore contain at least $t_{n-1}$ distinct points. It follows that
\[
               \sum_{i\in S}m_i\ge t_{n-1}\qquad(S\in\Sides).
\]
Dividing by $t_{n-1}$ gives a fractional transversal, so $t_n\ge\rho t_{n-1}$.

For the reverse bound divide an optimal fractional transversal by $\rho$ to get a probability distribution on $[r]$. Each side has probability at least $1/\rho$. A point drawn with independent coordinates then meets any prescribed rectangle with probability at least $\rho^{-n}$. For $N$ independent points, the probability that some rectangle is missed is at most
\[
         |\Sides|^n(1-\rho^{-n})^N
                       \le \exp(n\log|\Sides|-N/\rho^n).
\]
The ceiling in the statement makes this at most $e^{-1}$. Discarding repetitions leaves a transversal. Taking $n$th roots yields the first limit. For the second, apply the scaling and rounding argument of~\eqref{anycover} directly to $\Sides$ in Theorem~\ref{multi}, giving
$\rho\le D_b(G_1)/b\le\rho+r/b$.
\end{proof}

The factor $1+n\log|\Sides|$ pays for the union bound over $|\Sides|^n$ rectangles. It can be unnecessary. For the full cut family every singleton is a side, so every point of $[r]^n$ is itself required by a singleton rectangle. In this case $D_1(G_n)=r^n=\rho^n$.

The exponential rate can be two even when the original dimension is arbitrarily large. Take all cuts into two $k$-element sides on $[2k]$. A set meets every $k$-set precisely when it has at least $k+1$ points. Complementary sides require total fractional weight at least two, attained by assigning weight $1/k$ to every point. Thus $D_1(G_1)=k+1$ while $\rho=2$.

\end{document}